\pdfoutput=1
\pdftrailerid{}
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{HTML}{164F73}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{
  pdftitle={Shuffle Squares Are 5-Avoidable},
  pdfauthor={Jason Davies},
  pdfkeywords={combinatorics on words, shuffle squares, pattern avoidance, Lean 4}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\eps}{\varepsilon}
\newcommand{\A}{\mathcal A}
\newcommand{\Q}{\mathcal Q}
\newcommand{\D}{\mathcal D}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\thinspace\nolinkurl{#1}}}
\title{Shuffle Squares Are 5-Avoidable}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\nolinkurl{jason@jasondavies.com}}}}
\date{December 13, 2026}

\begin{document}
\maketitle

\begin{abstract}
A shuffle square is an interleaving of two copies of a nonempty word.
We prove that at least $3.537^n$ words of length $n$ on five letters
avoid shuffle squares as factors. We give deterministic polynomial-time
algorithms to select a word by index from a family of
$\lceil 3.537^n\rceil$ such words and to recover its index.
As $n$ varies, index zero gives the successive prefixes of a single
infinite shuffle-square-free word. The proof combines elementary
counting with a finite certificate of integer inequalities verified in Lean~4.
\end{abstract}

\section{The result}

In $\mathbf{01}0\mathbf{2}12$, the positions $1,2,4$ and $3,5,6$ both
spell $012$. A word is a \emph{shuffle square} if its positions can be
partitioned in this way into two subsequences spelling the same nonempty
word. Call a word \emph{free} if none of its factors (contiguous blocks)
is a shuffle square.

Guégan and Ochem~\cite{GO} proved that an infinite free word exists on
seven letters. Bulteau, Jugé and Vialette~\cite[Theorem~1 and \S5]{BJV}
proved that at least $4.56^n$ words of length $n$ on six letters are
free and asked which alphabet sizes admit a polynomial-time construction.
We settle the five-letter case of the avoidance problem listed by
Amarilli~\cite{A}. The construction works on every alphabet of size at
least five.

\begin{theorem}\label{thm:main}
Let $\A=\{0,1,2,3,4\}$, and let $N_n$ count the free words in $\A^n$.
For every integer $n\ge 0$,
\[
                 N_n\ge\lambda^n,\qquad \lambda=\frac{3537}{1000}=3.537 .
\]
There is an infinite free word over $\A$ whose first $n$ letters can be
computed deterministically in time polynomial in $n$.
\end{theorem}

\paragraph{Idea of the proof.}
Keep the unmatched letters of the leading copy in a queue, as in
Buss and Soltys~\cite{BS}. We combine this idea with the suffix weights
used by Rosenfeld~\cite{R} for ordinary squares. Each prefix has a budget
determined by its suffix state. Each unfinished shuffle incurs a charge
that depends on both its queue and that same state. Completing a shuffle
costs the entire budget. We keep a prefix only if its score, the budget
minus all charges, is positive.

Summed over the five extensions of a prefix, the budgets left after
starting new queues grow by a factor of at least $3.537$. The total
charge for the successors of any old queue grows by a factor of at most
$3.535$. Comparing these rates gives the count. The strict gap lets us
periodically forget part of each queue and thereby represent all the
histories by weighted automata of polynomial size.

\section{The score of a prefix}\label{sec:score}

Write $\eps$ for the empty word. A \emph{history} starts at any position
by putting its letter in a queue. At each subsequent letter $a$ we may
push $a$ onto the back, or pop the front letter if it equals $a$.
The history ends as soon as its queue is empty. In the following
history the bold letters are pushes.
\[
\begin{array}{r@{\qquad}cccccc}
 \text{Input} & \mathbf{0} & \mathbf{1} & 0 & \mathbf{2} & 1 & 2\\
 \text{Queue after the move} & 0 & 01 & 1 & 12 & 2 & \eps
\end{array}
\]
Let $\Q(w)$ be the multiset of queues after reading $w$, one per history
still active or ending at the last letter. Thus $\Q(\eps)=\varnothing$.
To form $\Q(wa)$, start with the one-letter queue $a$. For each nonempty
$q\in\Q(w)$ add $qa$ and, if $q=at$, also add $t$.

\begin{lemma}\label{lem:return}
If a suffix of $w$ is a shuffle square, then $\eps\in\Q(w)$.
\end{lemma}
\begin{proof}
Fix a partition of the suffix into two copies. Take the last cut strictly
before the end at which the two copies have contributed equally many
letters. The cut at the start is always a candidate. From the chosen
cut one copy leads strictly until the end. Push its letters and pop on
the others. The two remaining subsequences agree, so every pop is legal
and the last one empties the queue.
\end{proof}

\paragraph{Budgets and charges.}
Choose budgets $V(w)$ and charges $C(w,q)$ satisfying
\[
  0<V(\eps),\qquad 0\le V(w)\le V(\eps),\qquad
  C(w,q)\ge0,\qquad C(w,\eps)=V(w).
\]
A completed shuffle thus costs the entire budget. Subtracting one charge
per history gives the \emph{score}
\[
                P(w)=V(w)-\sum_{q\in\Q(w)}C(w,q).
\]
Put $\rho=707/200=3.535$. We require two inequalities, for every $w$
and every nonempty queue $q=bt$ with front letter $b$.
\begin{align}
 \sum_{a\in\A}\bigl(V(wa)-C(wa,a)\bigr)&\ \ge\ \lambda V(w),
   \label{eq:outer}\\
 \sum_{a\in\A} C(wa,qa)+C(wb,t)&\ \le\ \rho C(w,q).
   \label{eq:inner}
\end{align}
The first pays for starting a history at the new letter. The second
bounds the cost of all five pushes and the one possible pop of an old queue.

\begin{proposition}\label{prop:growth}
These conditions give $N_n\ge\lambda^n$ and an infinite free word.
\end{proposition}
\begin{proof}
If $P(w)>0$, no queue is empty. Sum~\eqref{eq:inner} over $\Q(w)$ and
subtract the result from~\eqref{eq:outer} to obtain
\begin{equation}\label{eq:growth}
 \sum_{a\in\A}P(wa)
 \ \ge\ \lambda V(w)-\rho\bigl(V(w)-P(w)\bigr)
 \ \ge\ \lambda P(w),
\end{equation}
since $\rho\le\lambda$. Start at $\eps$, which has score $V(\eps)$, and
keep all children of positive score at each step. Every retained word is
free by Lemma~\ref{lem:return}, since a forbidden factor would end at a
prefix of nonpositive score.

Discarding nonpositive children can only increase the sum in~\eqref{eq:growth}.
Hence the scores at depth $n$ sum to at least $\lambda^n V(\eps)$.
Each is at most $V(\eps)$, giving the count. Every retained word has a
retained child, so choosing the least $a$ with $P(wa)>0$ at each step
gives an infinite free word.
\end{proof}

\newpage
\section{Finite inequalities for unbounded queues}\label{sec:finite}

The queues in~\eqref{eq:inner} can be arbitrarily long. We separate
the charge into a factor computed from the full queue and a table entry
that depends on only a few of its letters.

\paragraph{States and letter names.}
A finite automaton starts in state $s_0$ with the original letter names.
In state $s$ a letter with current name $a$ determines a new state $s_a$
and a permutation $\pi_a$ of $\A$. After the move apply $\pi_a$ to
all current names, including those in every queue. This lets us share
states between prefixes that differ only by a renaming. It preserves
matches and merely reorders the five summands in~\eqref{eq:outer}
and the five pushes in~\eqref{eq:inner}.

\paragraph{Charges.}
Let $e(q)$ count adjacent equal pairs in $q$. The \emph{descriptor}
$\delta(q)$ records the height $h=\min\{|q|,12\}$ and the following letters.
\[
\begin{array}{c@{\qquad}l}
 h\le 5 & \text{all letters of }q,\\
 h\ge 6 & \text{the first three letters and the last letter of }q.
\end{array}
\]
Write $\eps$ also for the empty descriptor. For each state $s$ take
a table of nonnegative integers $f_s(d)$ with $v_s=f_s(\eps)$,
$v_{s_0}>0$ and $v_s\le v_{s_0}$. At a prefix $w$ in state $s$,
writing $q$ in the current names, set
\[
 V(w)=v_s,\qquad C(w,q)=\phi(q) f_s(\delta(q)),\qquad
 \phi(q)=2^{-|q|-e(q)}.
\]
In particular $C(w,\eps)=V(w)$. The extra discount for equal neighbors
reflects a restriction on completion. Popping two equal letters in
succession would itself produce a shuffle square.

\paragraph{One move.}
Fix $q=bt$ with descriptor $d$ and work in the current names, before
renaming. A push of $a$ determines the new descriptor $d^+_a=\delta(qa)$.
A pop may expose hidden letters. The possible descriptors $\delta(t)$
form the following set $\D^-(d)$.
\begin{itemize}
\item If $h\le5$, delete the first letter. This gives $\eps$ at height one.
\item If $h\ge6$, use height $h-1$, allowing also height $12$ if $h=12$.
Keep the old second and third letters as the new first two, and keep
the last letter. Fill the remaining stored positions arbitrarily.
\end{itemize}
For example, $\mathtt{012340}$ and $\mathtt{012310}$ have the same
descriptor. Popping $\mathtt{0}$ leaves $\mathtt{12340}$ and
$\mathtt{12310}$, two of the $25$ possibilities. Each actual queue
has only one pop, so we take the \emph{maximum} charge over the set.

Only the ends of the queue affect the change in $\phi$. Keeping the
first three letters lets us see the first two even after a pop.
The ratios, scaled by $200$, are
\begin{align*}
 p_a=200\,\frac{\phi(qa)}{\phi(q)}
   &=\begin{cases}
       50 & \text{if $a$ is the last letter of $q$,}\\
       100 & \text{otherwise,}
     \end{cases}
 & r=200\,\frac{\phi(t)}{\phi(q)}
   &=\begin{cases}
       800 & \text{if $t$ starts with $b$,}\\
       400 & \text{otherwise.}
     \end{cases}
\end{align*}

\paragraph{Integer tests.}
Write $H_a(u)=f_{s_a}(\pi_a u)$, applying $\pi_a$ to the stored letters.
At every state $s$, and in the second test for every nonempty descriptor
$d$ with front letter $b$, check
\begin{align}
    3537 v_s+500\sum_a H_a(\delta(a)) &\ \le\ 1000\sum_a v_{s_a},
       \label{eq:testOuter}\\
    \underbrace{\sum_a p_a H_a(d^+_a)+
       r\max_{u\in\D^-(d)} H_b(u)}_{\displaystyle R_s(d)}
      &\ \le\ 707 f_s(d). \label{eq:testInner}
\end{align}
Since $\phi(a)=1/2$, test~\eqref{eq:testOuter} gives~\eqref{eq:outer}.
Multiplying~\eqref{eq:testInner} by $\phi(q)/200$ gives~\eqref{eq:inner}
for every $q$ with descriptor $d$, since renaming preserves $\phi$.

\section{The certificate}\label{sec:cert}

Any transition table and weights passing the tests of Section~\ref{sec:finite} suffice.
We give one such choice.

\paragraph{Suffix states.}
A shuffle square is \emph{minimal} if it contains no shorter shuffle
square. Take the minimal shuffle squares of length at most twelve as
patterns. Normalize words by naming letters $0,1,\ldots$ in order of
first appearance. The states are the normalized proper prefixes of the
patterns, including $s_0=\eps$, together with a sink.

If a suffix of $sa$ normalizes to a pattern, go to the sink, which
loops on every letter. Use the identity permutation on these transitions.
Otherwise take the longest suffix that normalizes to a state $s_a$.
Its normalizing permutation $\pi_a$ assigns the remaining names to unused
letters in increasing order of their old names. This detects every new
pattern, since deleting its last letter leaves a prefix already visible
as a suffix of the previous state.

\paragraph{Computing the table.}
Set $v_s=M=10^9$ at every nonsink state and all other entries to zero.
Keep the sink at zero throughout. A normalization updates all nonsink
budgets simultaneously by
\[
 v_s\gets\left\lfloor M\,\frac{B_s}{B_{s_0}}\right\rfloor,
 \qquad B_s=2\sum_a v_{s_a}-\sum_a H_a(\delta(a)).
\]
Normalize 50 times, then make 220 sweeps through heights $1,\ldots,12$
in increasing order, normalizing once after each sweep. At each height
simultaneously update all nonsink entries of that height by
\[
 f_s(d)\gets\left\lfloor\frac{50 R_s(d)}{35345}\right\rfloor+100,
\]
using the latest values at other heights. The divisor $35345/50=706.9$
leaves room for rounding in~\eqref{eq:testInner}. Only the final tests
matter.

\paragraph{Checking the inequalities.}
Interleaving two copies of each word of length one to six and keeping
only minimal results gives $469$ patterns up to renaming and $1\,394$
nonsink states. We test all $8\,280=\sum_{i=1}^5 5^i+7\cdot5^4$
nonempty descriptors at each state. The largest budget is $v_{s_0}=10^9$.
The table gives the least slack (right side minus left side) over nonsink states.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Test & Instances & Minimum slack\\
\midrule
\eqref{eq:testOuter} State & $1\,394$ & $49\,343\,297$\\
\eqref{eq:testInner} State and descriptor & $11\,542\,320$ & $506\,542$\\
\bottomrule
\end{tabular}
\end{center}
For example, every first letter gives state $\mathtt{0}$ and queue
$\mathtt{0}$ after renaming. The five scores sum to
\[
    5\bigl(727\,928\,286-\tfrac12\cdot40\,919\,844\bigr)
       =3\,537\,341\,820>\lambda V(\eps).
\]
At the sink both tests hold with equality.
Proposition~\ref{prop:growth} now proves the count in Theorem~\ref{thm:main}.

\paragraph{Code and Lean proof.}
See \url{https://github.com/jasondavies/shuffle-square-5}.

Run \code{python3 code/reproduce_five.py} to generate the table and check
it with an independent C++ verifier. Each side has at most six terms
with 32-bit entries and coefficients at most $3537$, so 64-bit arithmetic
suffices.

Run \code{lake exe cache get} and \code{make lean} to build the proof
and list its axioms. We pack entries as base-$2^{44}$ digits and prove
in Lean that carries cannot affect comparisons. The reader supplies only
numerals. Lean~4 checks each batch by kernel reduction (\code{decide +kernel})
and verifies the count, both construction rules, the automaton recurrence
and vertex bound, integer scaling and the decoding identity.
Section~\ref{sec:poly} gives the running-time argument.

\section{Periodic replacement of queues}\label{sec:reset}

The direct rule of Proposition~\ref{prop:growth} is primitive recursive.
At length $n$ there are at most $2^n-1$ histories, since each step starts
one and gives each old history at most two successors. Queue lengths are
at most $n$ and charge denominators divide $4^n$, so bounded loops and
integer arithmetic suffice.

To get polynomial time we periodically replace a queue by a family of
queues. This gives less weight to the original history, which might
complete a shuffle square. To compensate, we multiply its weight at
each move by $\beta=\lambda/\rho$, the factor allowed by~\eqref{eq:inner}.
We stagger the replacements over $K$ copies, where
\[
       \beta=\frac{3537}{3535},\qquad K=1500,\qquad
       \beta^{2K}\ge\left(\frac{747}{707}\right)^{30}>5 .
\]
The first inequality follows from Bernoulli's inequality applied to $\beta^{100}$.

\paragraph{Generations.}
Use the original letter names until computing charges. Split a nonempty
queue as $xy$. At the start of a generation $x$ is the whole queue and $y=\eps$.
Pushes append to $y$ and pops remove letters from the front of $x$.
When $x$ runs out, promote $y$ by setting $(x,y)\gets(y,\eps)$.
An empty promotion ends the history. In the example of
Section~\ref{sec:score}, the input splits as $0\mid10\mid21\mid2$.
After the initial push the three blocks exhaust $0$, $1$ and $2$ in turn.

\paragraph{Phases.}
At each position start a one-letter queue of mass $1/K$ in each
phase $c=0,\ldots,K-1$. At every subsequent move each successor receives
$\beta$ times the current mass. At every promotion advance the phase by
one modulo $K$. Define the \emph{profile} of a queue by
\[
                        \sigma(q)=(|q|,\delta(q),e(q)).
\]
If the new phase is zero, replace the promoted word $y$ of mass $m$
by all $z$ with $\sigma(z)=\sigma(y)$, each of mass $m/5^{|y|}$. For example,
$\mathtt{012340}$ and $\mathtt{012310}$ from Section~\ref{sec:finite}
have the same profile. There are at most $5^{|y|}$ choices, including
$y$ itself. If $y=\eps$, it stays empty.
Let $\widetilde P(w)$ be the score obtained by weighting each charge
$C(w,q)$ by the mass of its history.

\begin{lemma}\label{lem:replacement}
For every $w$, $\sum_a\widetilde P(wa)\ge\lambda\widetilde P(w)$.
If a suffix of $w$ is a shuffle square, then $\widetilde P(w)\le0$.
\end{lemma}
\begin{proof}
At a fixed prefix all queues of a given profile cost the same.
A replacement therefore cannot increase the total charge. By~\eqref{eq:inner}
the successors of each history across all five letters cost at most
$\beta\rho=\lambda$ times its charge. Empty queues have no successors.
The new histories at each child have total mass one, so subtracting as
in~\eqref{eq:growth} proves the first assertion.

Now follow the history of Lemma~\ref{lem:return} from each starting phase
$c$, always choosing the original word at a replacement. Let $m_c$ be
its final mass. Suppose the history has $p$ pushes, including the initial
letter, and $p$ pops. The phases advance together, so at each promotion
exactly one of the $K$ paths replaces its queue. Every letter pushed
after the first belongs to exactly one promoted generation. Thus in the
\emph{product} of the masses each of these $p-1$ letters costs a factor
of $1/5$ just once. Each path gains a factor $\beta$ on $2p-1$ moves.
By the arithmetic--geometric mean inequality,
\[
 \left(\sum_c m_c\right)^K\ge\prod_c(Km_c)
 =\frac{\beta^{K(2p-1)}}{5^{p-1}}
 =\beta^K\left(\frac{\beta^{2K}}{5}\right)^{p-1}\ge1.
\]
These paths end at $\eps$, so their combined charge is at least $V(w)$.
\end{proof}

Choosing the least letter of positive modified score gives an infinite
free word. The two rules first differ at position $22$.
\begin{center}
\begin{tabular}{@{}ll@{}}
 Direct & \texttt{010201030102012310340103010201030401031201210213}\\
 Modified & \texttt{010201030102012310340201}
\end{tabular}
\end{center}

\section{Deterministic polynomial time}\label{sec:poly}

To evaluate $\widetilde P(w)$ for $w=w_1\cdots w_n$, group histories by
the start of their last generation. At cut $t$, just after $w_t$, let
$A_{t,c}(x)$ be the mass starting a generation $x$ in phase $c$, with
$x=\eps$ for completions. Represent each $A_{t,c}$ by an acyclic weighted
automaton. A path contributes the product of its initial, edge and terminal
weights to the mass of the word it spells. All weights are nonnegative.
Write $[x]$ for unit mass at $x$.

\paragraph{One complete generation.}
To exhaust $x$ on the last letter of a block $u$, split $u$ into
$x$ (pops) and $y$ (pushes) with the last letter assigned to $x$.
Given an automaton $A$, form $F(A,u)$ by adding mass $A(x)$ to $y$
for each such interleaving, leaving $\beta^{|u|}$ aside. For example,
$F([\mathtt{02}],\mathtt{0102})=[\mathtt{10}]+[\mathtt{01}]$,
since the first or third letter can supply the pop of $\mathtt{0}$.

For each vertex $v$ of $A$ and nonempty suffix $s$ of $u$, construct one
output vertex $F(v,s)$. Write $A_v(a)$ for the mass of $a$ starting at
$v$ with unit weight. For $r\ne\eps$ use
\[
 F(v,a)=A_v(a)[\eps],\qquad
 F(v,ar)=a\,F(v,r)+\sum_{v\xrightarrow{a,d}v'}d\,F(v',r).
\]
A push prepends $a$ to the output. A pop follows a matching edge of
weight $d$. The base case forces the last pop, so this counts each choice
once per input path. Form the sums by adding terminal weights and copying
outgoing edges with their multipliers, merging parallel edges and sharing
successors. Use the initial weights of $A$ at the vertices $F(v,u)$.

\paragraph{Combining cuts.}
Let $\mathcal R_0$ perform replacement and let $\mathcal R_c$ be the identity for $c\ne0$.
Each generation is a new start or has a unique preceding cut $j$, so
with phases modulo $K$ we have
\[
 A_{t,c}=\frac1K[w_t]+\mathcal R_c\left(
 \sum_{j=1}^{t-1}\beta^{t-j} F(A_{j,c-1}, w_{j+1}\cdots w_t)\right).
\]
Compute these rows in increasing order of $t$. An empty queue at $j$
cannot contribute to a later row since $F$ requires a pop.

The key is that replacement bounds the size of a row independently of
earlier rows. There are $O(n^2)$ profiles, since only length and $e$
grow. Two profiles determine the profile of a concatenation, including
a possible equality across the join. Summing path weights by vertex
and profile therefore gives the total mass $M_s$ at each profile $s$.
For $\mathcal R_0$ start at $\sigma(\eps)$ and append letters deterministically
up to length $n$ with unit edge weights. Use one vertex per profile $s$
and terminal weight $M_s/5^\ell$ at length $\ell$.

Let $r_c$ be the maximum row size in phase $c$, measured in vertices.
Thus $r_0=O(n^2)$. For $c>0$ the singleton and at most $n$ blocks of
length at most $n$ give, by disjoint union,
\[
               r_c\le 2+n^2r_{c-1},\qquad r_c=O(n^{2c+2}).
\]
Even the temporary sum before $\mathcal R_0$ uses at most $n^2r_{K-1}$ vertices.
There are at most five edges per ordered pair of vertices.

\paragraph{Unfinished generations.}
Charge all of $A_{n,c}$, including $\eps$, in each phase. For $j<n$
scan $w_{j+1}\cdots w_n$ from $A_{j,c}$, combining masses at each pair
of a vertex and a profile of the pushed word $y$. A push updates that
profile. A pop follows a matching edge and multiplies by its weight.
From each reached vertex compute the profile totals of the
\emph{nonempty} tails $x'$ by the same traversal as for $\mathcal R_0$.
Multiply the two masses and charge $x'y$ using its profile and the
factor $\beta^{n-j}$. The condition $x'\ne\eps$ ensures that the
generation begun at $j$ is still current, so we count each history once.

\paragraph{Bit complexity.}
Scale masses at cut $t$ by $KD^t$, where $D=5\cdot3535$. A start has
weight $D^t$ and each move multiplies by $B=D\beta=5\cdot3537$.
At replacement all $\ell$ promoted letters were pushed in the preceding
block, so $5^\ell$ divides the scaled mass. Each move branches at most
twice and replacement cannot increase total mass. The total scaled mass
$W_{t,c}$ of $A_{t,c}$ therefore satisfies, by induction,
\[
 W_{t,c}\le D^t+\sum_{j=1}^{t-1}(2B)^{t-j}W_{j,c-1}
 \le (2B)^t\left(1+\sum_{j=0}^{t-1}2^j\right)=(4B)^t .
\]
In the row recurrence, use $D^t$ and $B^{t-j}$ in place of $1/K$ and
$\beta^{t-j}$. Apart from the exact division above we only add and multiply,
so all weights are integers. Discard vertices and edges lying on no positive path.
Each remaining weight is bounded by a path product, hence by the total
mass. So is the sum of continuation weights from a vertex, by fixing
a positive path to it. A partial block adds at most a factor $(2B)^n$.
Thus $O(n)$ bits suffice. Since $|q|+e(q)\le2n$, multiplying charges
by $4^n$ clears their denominators. The resulting integer
$KD^n4^n\widetilde P(w)$ also has $O(n)$ bits.

All recurrences take polynomially many operations. Testing at most five
children per letter proves Theorem~\ref{thm:main}. The bound for a single
row already allows $O(n^{3000})$ vertices. See \code{code/polynomial.py}
for an implementation.

\begin{corollary}\label{cor:index}
For each $n\ge0$ we can encode $0,\ldots,\lceil\lambda^n\rceil-1$ as
distinct free words of length $n$ and recover the index from each such
word, all in deterministic polynomial time.
\end{corollary}
\begin{proof}
At prefix $w$ with $k$ letters left to write, assign capacity
\[
 L_k(w)=\left\lceil\lambda^k\,
              \frac{\max\{\widetilde P(w),0\}}{V(\eps)}\right\rceil .
\]
The root has capacity $\lceil\lambda^n\rceil$ and $L_0(w)\le1$.
By Lemma~\ref{lem:replacement}, $\sum_a L_k(wa)\ge L_{k+1}(w)$,
since rounding up each summand gives at least the ceiling of their sum.

Give consecutive intervals of indices to the children in alphabet order,
filling each to capacity until the parent's interval is exhausted.
Follow the child containing the given index. Every chosen prefix has
positive score, so the word is free. Its final interval is a singleton.
Following the letters recovers this interval and hence the index.
Computing capacities from scores needs only $O(n)$-bit arithmetic.
\end{proof}

Index zero takes the first positive child at every step, giving the prefix
of the modified rule. At $n=12$ there are $3\,833\,723$ indices, and
\code{code/indexed.py} maps $1\,000\,000$ to $\mathtt{120412141310}$.

\paragraph{Use of AI.}
At the author's direction, GPT-6.3-Astra developed the proofs, wrote the
code and Lean formalization, and drafted and revised the manuscript.


\begin{thebibliography}{9}
\small\setlength{\itemsep}{2pt}
\bibitem{A} A. Amarilli.
\href{https://a3nm.net/work/research/questions/\#words-without-shuffle-squares}{Words without shuffle squares}.
\emph{List of open questions}.
\bibitem{BJV} L. Bulteau, V. Jugé and S. Vialette.
On shuffled-square-free words. \emph{Theoretical Computer Science}
\textbf{941} (2023), 91--103. \doi{10.1016/j.tcs.2022.10.028}.
\bibitem{BS} S. Buss and M. Soltys.
Unshuffling a square is NP-hard. \emph{Journal of Computer and System Sciences}
\textbf{80} (2014), 766--776. \doi{10.1016/j.jcss.2013.11.002}.
\bibitem{GO} G. Guégan and P. Ochem.
A short proof that shuffle squares are 7-avoidable.
\emph{RAIRO -- Theoretical Informatics and Applications}
\textbf{50} (2016), 101--103. \doi{10.1051/ita/2016007}.
\bibitem{R} M. Rosenfeld.
Avoiding squares over words with lists of size three.
Preprint (2026). \arxiv{2611.26768}.
\end{thebibliography}
\end{document}